\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[Smooth spatial maximizers]{Every continuously differentiable unit-speed spatial hull volume maximizer is a one-turn helix}
\begin{abstract}
We prove that a spatial path maximizing convex hull
volume among all unit-length paths, if continuously
differentiable in arclength, must be the one-turn helix
of pitch angle $\arcsin(1/\sqrt3)$. More generally we
treat maximizers lying on their hull boundary without
planar facets. A second difference argument excludes
nonextreme boundary contacts. Each of two triangulations
of an approximating hull then reduces in the limit to
successive additions at the ends of a list. We control
the resulting determinants by a variation inequality
and prove rigidity under rapidly alternating choices
of ends.
\end{abstract}
\maketitle

\section{The result}
Let $W$ be six times the volume of the convex hull
and $M$ its maximum over rectifiable spatial paths of
traversal length at most one, as in \cite[II.4]{K}.
The reference unit-speed helix
\[
  r(s)=\left(\frac{\sqrt{2/3}}{2\pi}\cos 2\pi s,
             \frac{\sqrt{2/3}}{2\pi}\sin 2\pi s,
             \frac{s}{\sqrt3}\right),\qquad 0\le s\le1
\]
has $W=B=1/(3\sqrt3\pi)$ by \cite{Var}. Let $\gamma$
be an unrestricted maximizer in arclength, and let
$K$ be its hull.
\begin{theorem}\label{main}
If $\gamma$ lies on $\partial K$ and $K$ has no
two-dimensional face, then $\gamma$ is congruent to
$r$, allowing reflection and reversal. These hypotheses
hold whenever $\gamma$ is continuously differentiable.
\end{theorem}
Thus $M>B$ would require a tangent jump on every
maximizer. The theorem does not give the needed
regularity and does not address an optimizer only
within a smooth class. We use the height and pressure
results of \cite{H}, the endpoint chord theorem of
\cite{E}, boundary approximation from \cite{Trace}
and the signed variation inequality of \cite{Swept}.

\section{Every boundary contact is extreme}
\begin{lemma}\label{extreme}
No point of $\gamma$ lies in the relative interior
of a nontrivial segment in $\partial K$.
\end{lemma}
\begin{proof}
Suppose the point is $p$ and the segment has ends
$A,C$. Take a supporting plane through the segment.
We can assume $A,C$ extreme by extending in a face
of dimension one. In a planar facet there are exactly
three path contacts forming its vertices by \cite{H},
which already excludes $p$. Thus $A,C$ are path
points. Take a continuously differentiable scalar
function $f$ on the parameter interval equal to one
at the label of $p$ and zero at the two other labels.

Use the transverse projection from \cite[Section 2]{Ends}.
Project along $AC$, putting the segment at zero in
the transverse plane. Zero is on the projected boundary.
Choose a bounding ray of the closed tangent cone there,
and coordinates $y,z$ with that ray the positive $y$
axis and $K$ in $z\ge0$. Then there are points $P_j$
of $K$ with transverse coordinates $(y_j,d_j)$,
$y_j>0$, $y_j\to0$, $d_j=o(y_j)$. Indeed approximate
the ray by projected directions and shrink towards zero.

Move the path by adding $t f$ in the $z$ coordinate
and denote its sixfold volume by $W(t)$. Projection
along $z$ is unchanged. In each fibre the upper height
and negative lower height are convex in $t$ by taking
extrema over the fixed convex representations. Also
\[
                W(t)+W(-t)-2M=O(t^2)
\]
by the upper bounds from cubed length and the uniform
second order expansion of the norm at unit velocities.

On a fixed positive length subinterval of $[A,C]$
about $p$, points have two convex representations with
$f$ averages differing by at least $1/2$. Use $A,C$
alone or use $p$ with one of these two endpoints.
Mix both with a fixed representation of $P_j$ at
fraction $\lambda\in[0,1/2]$. The projected base
points sweep a strip of area at least a fixed positive
multiple of $y_j$ since the longitudinal lengths
are reduced by at most half. Both representations
give height $\lambda d_j$ and their slopes differ
by at least $1/4$. The original lower height is
nonnegative. Thus on this strip the second difference
of the negative lower height is at least $t/4-d_j$
for $t>0$, by testing the two representations with
opposite signs. Taking $t_j=8\max(d_j,y_j^2)$ yields
a volume second difference at least $c t_j y_j$
with $c>0$. This contradicts $t_j=o(y_j)$ and the
quadratic bound.
\end{proof}

\begin{lemma}\label{smooth}
If $\gamma$ is continuously differentiable then it
lies on $\partial K$ and $K$ has no planar facet.
\end{lemma}
\begin{proof}
Both ends are exposed by strict height \cite{H}.
Any open component in the interior of $K$ is straight:
a shorter chord replacement on a compact subinterval
there would preserve all extreme points and permit
scaling up. The initial endpoint of such a component
has a supporting plane. If its parameter is interior
to the path, the tangent lies in that plane, forcing
the straight portion to lie in it too. A component
beginning at a path end is excluded by the absence of
straight terminal intervals in \cite{E}.

A facet would have three contact labels by \cite{H},
at least one interior. At that label it contributes
twice its area to the positive pressure measure by
barycentric integration over the facet as in \cite{H}.
The resulting atom cannot have zero vector integral:
all its normals have strictly positive scalar product
with the vector from a fixed interior ball centre to
the contact, uniformly by the radius. But the vector
measure on interior labels is $-3M\,d\tau$, where
$\tau$ is the unit tangent, and has no atom for a
continuous tangent.
\end{proof}

\section{Closing the sampled path}
Assume now the geometric hypotheses of Theorem~\ref{main}.
By \cite{H} the path is injective and by
Lemma~\ref{extreme} every label is extreme. Thus each
supporting plane meets at most two labels. The endpoint
chord is on the boundary by \cite{E}.

We use polygonal approximations with vertices in path
order, their successive steps exposed edges of their
hull, and their total lengths tending to one. Here
vertices may move off $K$. For clarity, the construction
of \cite[Section 2]{Trace} gives these properties: smooth
the convex gauge and move the path radially to its new
unit level, with velocities converging in $L^1$. On
that smooth positively curved surface use lifted short
chords, erase loops and round corners to obtain a smooth
simple regular arc. The total length bound follows
exactly as for the projected lengths there since a
lifted chord of displacement $v$ has derivative
$v+O(|v|^2)$ in unit interval time. Loop deletion
does not increase length and skips only intervals of
vanishing diameter in parameter by injectivity of
the limiting path. The ends converge to the original
ends. Sufficiently dense ordered samples have exposed
successive edges by tilting the normal to equalize
the values at two adjacent samples, using strict local
normal curvature. Thus the images converge to the
path, the maximum step tends to zero and the upper
limit of length is at most one.

In fact after normalization to constant speed on
$[0,1]$ the approximations converge uniformly to
$\gamma$ and their lengths converge to one. Every
subsequential limit is a $1$-Lipschitz traversal of
the image with the prescribed ends. Between any two
of its parameters its length is at least the length
of the intervening simple subarc, by continuity of
the inverse on the image and ordered intermediate
visits. Its arclength coordinate along $\gamma$ is
therefore $1$-Lipschitz from zero to one, hence the
identity.

We may trim a vanishing length at both ends to ensure
an exposed closing edge. Take boundary points of the
sample hulls approaching the midpoint of the endpoint
chord, for example along a ray from a common interior
point. Choose facets containing them. Every limiting
support plane contains the two ends and no other
path point. Thus all vertices of the chosen facets
lie in shrinking neighborhoods of the two ends, with
both neighborhoods represented since the midpoint
is approached. Some edge of each facet crosses between
the neighborhoods. Trim to the subpath between its
end labels. By uniform convergence and injectivity
this discards length tending to zero. Exposed edges
between retained vertices persist and the new hulls
still converge to $K$. Rescale by factors tending to
one so the polygonal lengths are one.

\section{Two triangulated disks}
Triangulate the hull boundary using its vertices.
The closed edge cycle through all vertices cuts the
sphere into two disks, each a triangulation of the
ordered polygon. Write the open steps $v_1,\ldots,v_n$
and vertices $P_i=\sum_{j\le i}v_j$ with $P_0=0$,
translating if needed. In either disk $T$ orient all
triangles by increasing indices and let $A_T$ be the
sum of the determinants of their three position vectors.
These orientations agree within the disk. Thus
$W=|A_{T_1}-A_{T_2}|$ by the oriented boundary formula.

Root each disk at the closing edge. Its incident
triangle splits the list into left and right blocks,
and recursively each block of two or more steps has
a triangle joining its ends to a splitting vertex.
For any list put $D=\sum v_i$, $Y=\sum_{i<j}v_i\times v_j$,
$H=D\cdot Y$. Define $F_T=H-2A_T$, measuring each
subproblem from its first vertex. Then
\[
 F_T=F_{\rm left}+F_{\rm right}
                 +Y_{\rm left}\cdot D_{\rm right}
                 -D_{\rm left}\cdot Y_{\rm right}.
\]
Indeed $H$ adds the two mixed terms with plus signs.
The root triangle has zero determinant and translating
the right disk adds $D_{\rm left}\cdot Y_{\rm right}$
to its sum by cancellation of internal edges.
Consequently $F_T$ is an increasing triple determinant
sum with coefficient $+1$ if the first split separating
the triple puts two members on the left, and $-1$ if
two on the right. Also
\begin{equation}\label{difference}
               W=\tfrac12|F_{T_1}-F_{T_2}|.
\end{equation}

Uniformly over all splits in both disks the smaller
child length tends to zero. Otherwise a triangle of
a subsequence would have three parameter labels with
both successive gaps bounded below. Its limiting
supporting plane would meet three distinct curve
points, which was excluded above.

Starting at the root, retain the longer child at
each split and set the shorter aside. The resulting
blocks, including the last single step, have maximum
length $\delta\to0$. Starting with that single step,
rebuild in reverse order, adding each set-aside block
on its original side one step at a time. Use the triple
coefficient $+1$ for a last insertion on the right,
$-1$ on the left. On triples in three distinct blocks
this exactly reproduces the original sign by the
first separating split. The absolute error is at most
twice the sum of length products of triples with two
members in one block, bounded by a constant times
$\sum_{\rm blocks}(\text{block length})^2\le\delta$.

Read the steps in insertion order with signs $\sigma_i$
for their insertion sides, right positive. On a triple
$i<j<k$ in this order the permutation sign to original
path order is $\sigma_j$: inserting $k$ on the left
crosses two steps. Thus the coefficient on its determinant
in insertion order is $\sigma_j\sigma_k$. Multiply
each vector by its own $\sigma_i$, choosing either
sign for the first insertion. The new coefficient is
$\sigma_i$. Reverse the list, introducing a common
minus sign. We obtain a unit-length polygon $x$ from
zero in removal order, with the removed vectors negated
for removal from the left and retained for removal
from the right. Writing $\sigma(t)$ for that side sign
on each step, we have
\begin{equation}\label{removal}
             F_T=-\int_0^1\sigma(t)y(t)\cdot x'(t)\,dt+o(1),
             \qquad y(t)=\int_0^t x\times x' .
\end{equation}
Indeed a last-index coefficient weights the change
of $x\cdot y$ along the corresponding step. The
variation theorem of \cite{Swept} gives $|F_T|\le B+o(1)$.
By \eqref{difference} and $M\ge B$, we obtain $M=B$
and both disks must attain the variation bound in
the limit.

\section{Rigidity under rapid changes of direction}
We prove the compactness statement needed for equality.
\begin{lemma}\label{compact}
Let $x_j$ start at zero with speed one on $[0,1]$,
$y_j=\int_0^t x_j\times x_j'$, and
$\int_0^1|y_j\cdot x_j'|\to B$. Along a subsequence
$x_j$ converges uniformly to a unit-speed reference
helix and $x_j'$ converges strongly in $L^2$ to its
velocity.
\end{lemma}
\begin{proof}
Pass to a uniform limit $x$ with weak $L^2$ limit
$u=x'$ of the velocities. Then $y_j\to y=\int x\times u$
uniformly by integration by parts and bounded lengths.
Take a weak $L^2$ limit $g$ of $|y_j\cdot x_j'|$.
Write $q=|y|$, $h=x\cdot y$ and $v=y\cdot u=h'$.
We have $g\ge|v|$ almost everywhere. Where $q>0$
write $u_\perp$ for the projection of $u$ perpendicular
to $y$. Then
\[
                    |u_\perp|^2+g^2/q^2\le1 .
\]
Indeed on $q\ge1/m$ use weak closedness of the convex
set of fields in the pointwise unit ball for the pair
of the projected velocities and the absolute axial
components relative to $y$. Uniform convergence permits
replacing $y_j$ by $y$ before this step. Take the
union over positive integers $m$. Where $q=0$, $g=0$.

We recall the continuation function of \cite{Swept}.
At state $(x,y)$ and remaining time $t$, let $V$ be
the largest possible absolute terminal scalar minus
$|h|$, with speed at most one. For suffix displacement
$z$ and area vector $w$ relative to its own start put
$a=|z|$, $b=|w|$, $c=|z\cdot w|$, $d=|z\times w|$.
Then
\[
 V=\max\left\{ c+\sqrt{q^2a^2+|x|^2 b^2+2|h|c+
                                      2|x\times y|d}\right\}
\]
over attainable suffix data, a compact set continuous
under time scaling. This is the rotation formula of
\cite{Swept}. The function is locally Lipschitz by
the original terminal optimization.

Along the limiting trajectory let
$V_s=V(1-s,x(s),y(s))$. We show
\begin{equation}\label{drift}
                             V_s'\le-g(s)
\end{equation}
almost everywhere, strictly if $g>(|h|)'$ and every
maximizing suffix has $c>0$. Work at differentiability
points, with $v=0$ almost everywhere on $h=0$.
When $q=0$ the continuation inequality suffices since
$g=0$. Otherwise negate $x,u$ if necessary so $h\ge0$,
leaving $y$ and $V_s$ unchanged. Now $v=(|h|)'$.
Compare a short step of duration $\delta$ at velocity
$u$ with one at
\[
                   u_*=u+(g-v)y/q^2 .
\]
The latter is admissible by the unit ball inequality
and gives new scalar $h+\delta g$. The ordinary
step gives $h+\delta v$ and approximates the actual
next state up to $o(\delta)$.

The reflected or adjusted state changes $|x|^2$
relative to the ordinary step by
$2\delta h(g-v)/q^2+O(\delta^2)$, and $q^2$ by
$O(\delta^2)$ since $y\cdot(x\times y)=0$. Therefore
$|x\times y|^2=|x|^2 q^2-h^2$ changes only to second
order. The norm itself does too: at a parallel pair
the new area vectors coincide and the new cross
products differ by $O(\delta^2)$. The radicand change
for the same suffix data is consequently
\[
               2\delta(g-v)(h b^2/q^2+c)+O(\delta^2).
\]
Here $h=0$ is allowed since then $v=0$. At any
maximizing data the present radicand is positive:
otherwise $a=0$, hence $c=0$, whereas straight
continuation gives $q(1-s)>0$. By compactness the
ordinary next maximizing data have radicands bounded
below. Testing them at the adjusted state shows that
its continuation value is at least the ordinary one
minus $O(\delta^2)$, with a positive linear gain if
$g>v$ and all present maximizers have $c>0$. The
continuation principle pays $\delta g$ on the adjusted
step. This proves \eqref{drift} and the strict assertion.

Since $\int g=B=V_0$ and $V_1=0$, equality holds
almost everywhere. If $g>(|h|)'$ on a set of positive
measure, take its essential infimum $s_0<1$. By
compactness along points of strict excess and equality
in \eqref{drift}, some maximizing data at $s_0$ have
$c=0$. But $V_{s_0}+|h(s_0)|=B$ since up to $s_0$
the integral of $g$ is exactly $|h(s_0)|$. The prefix
can thus be completed to a terminal signed extremizer
with suffix scalar of magnitude zero. This contradicts
the terminal equality case of \cite{Swept}: on every
positive length part of the helix the terminal scalar
has strictly positive magnitude. Indeed it is the
integral of increasing tangent determinants over ordered
time triples by Fubini. These determinants have a single
strict sign for distinct interior times, since the
horizontal components trace one circle in order and
the axial component is constant nonzero.
Consequently $g=(|h|)'$ almost everywhere, giving
$|h(1)|=B$. Thus $x$ itself is a unit-speed helix.
Equality of the limiting velocity norms upgrades weak
convergence to strong convergence in $L^2$.
\end{proof}

\section{Returning to the path order}
Use one of the two disks in \eqref{removal} and pass
to the subsequence of Lemma~\ref{compact}. The scalar
densities $y_j\cdot x_j'$ converge in $L^1$ to the
helix density $y\cdot x'$, which has one strict sign
on $(0,1)$: integrate the same tangent determinants
with final time fixed. Since the signed integrals with
$\sigma_j$ tend in magnitude to $B$ as well, after
taking a further subsequence one sign accounts for
all but a vanishing total length. Indeed the limiting
absolute density has a positive minimum on each compact
interior interval.

Delete steps of the minority sign. In removal order
the remaining steps are either the original vectors
in reverse order or the negated original vectors in
forward order, because each removal takes the current
leftmost or rightmost step. Reversing list order alone
gives an isometric copy of the reversed traversal by
central inversion. The deleted length tends to zero
in either list, so deletion changes each image by
vanishing Hausdorff distance after anchoring: all
surviving vertices move by at most that length and
each deleted run has diameter at most that length.
Thus the original limiting image is congruent to the
helix, by compactness of isometries after bounding
translations. Both parametrizations are injective and
unit speed. This proves Theorem~\ref{main}.

\texttt{Item20SmoothMax.lean} verifies scalar inequalities
for the contact strip, triangulation recurrence, block
and limiting velocity estimates. The boundary geometry,
compactness and equality theorem are written arguments.


\begin{thebibliography}{9}
\bibitem{Var} P. Gaur, First variations of convex hull volume
at the helix with cuts and branches, Paper 064 (2026).
\bibitem{Ends} P. Gaur, Boundary segments and flat ends
of spatial convex hull volume maximizers, Paper 085 (2026).
\bibitem{Trace} P. Gaur, A return chord is necessary for a
spatial volume maximizer with three leaves, Paper 087 (2026).
\bibitem{H} P. Gaur, Strict increase of height along every
spatial convex hull volume maximizing path, Paper 088 (2026).
\bibitem{E} P. Gaur, The endpoint chord of a spatial hull
volume maximizing path lies on the hull boundary, Paper 089 (2026).
\bibitem{Swept} P. Gaur, Sharp total variation of the signed
volume of initial spatial subarcs, Paper 098 (2026).
\bibitem{K}  Polyominoes with maximum convex hull:
a diploma thesis and beyond, \href{https://arxiv.org/abs/2612.18485}{arXiv:2612.18485} (2026).
\end{thebibliography}
\end{document}